\documentclass[11pt]{amsart}
\usepackage[letterpaper,textwidth=6.15in,textheight=8.65in,centering,headheight=13pt,headsep=19pt]{geometry}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Optimal Alphabet Diameters for Additive-Square-Free Words},pdfauthor={Chunqing Liu and Chuyu Liu},pdfkeywords={additive square; alphabet diameter; infinite word; prefix sums}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\DD}[2]{\Delta_{#1}#2}
\newcommand{\ran}{\operatorname{range}}
\newcommand{\dd}[1]{\Delta_{#1}}
\newcommand{\name}[1]{\texttt{#1}}
\newcommand{\ASF}{\mathrm{ASF}}
\title[Optimal alphabet diameters]{Optimal Alphabet Diameters\\for Additive-Square-Free Words}
\author{Chunqing Liu}
\author{Chuyu Liu}
\date{}
\thanks{The article and numerical tables are licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.}
\begin{document}
\begin{abstract}
Let $D_n$ be the least diameter of the set of values taken by an infinite
integer word that uses exactly $n$ letters and contains no adjacent
nonempty blocks of equal length and equal sum. We prove that
$D_n=n-1$ for every $n\ge14$. Our words take every value in
$\{0,\ldots,n-1\}$ infinitely often. For $14\le n\le32$ we shift the
letters of a fixed point of a 153-uniform substitution according to their
positions modulo 17. For $n\ge27$ we scale and round the prefix sums of
the same word. The rounding error is too small to cancel a nonzero
second difference, yet allows us to prescribe a letter at each of an
infinite sequence of disjoint pairs of cuts. We also give bounds for the
smaller alphabets. The least $N$ such that $D_n=n-1$ for all $n\ge N$ lies
between 6 and 14.
\end{abstract}
\maketitle

\section{The exact-range problem}

Write $\N=\{0,1,\ldots\}$. For an infinite word $w=(w_i)_{i\ge0}$ over $\Z$, put
\begin{equation}\label{eq:prefix}
 P_w(t)=\sum_{0\le i<t}w_i,\qquad
 \DD h{P_w}(i)=P_w(i)-2P_w(i+h)+P_w(i+2h).
\end{equation}
The word is \emph{additive-square-free} if $\DD h{P_w}(i)\ne0$ for all $i\ge0$ and $h\ge1$. Indeed, the second difference is the sum of the second of the two adjacent blocks minus the sum of the first. The prefix points $(i,P_w(i))$ therefore contain no three collinear points at equally spaced horizontal coordinates.

Let $\ASF$ denote the set of these infinite words. For $n\ge1$, define
\begin{equation}\label{eq:D}
 D_n=\min\{\max A-\min A:\ A\subset\Z,\ |A|=n,
       \ \exists w\in\ASF,\ \ran(w)=A\},
\end{equation}
where an empty minimum is $+\infty$. The equality $\ran(w)=A$ excludes unused letters. Enlarging an ambient alphabet alone cannot give a bound for a larger value of $n$. A nonconstant integral affine relabeling preserves avoidance, and translation preserves diameter. In particular, interval alphabets can be normalized to begin at zero.

\begin{theorem}\label{thm:main}
For every integer $n\ge14$ there is an infinite additive-square-free word $w$ with
\begin{equation}\label{eq:recurrent-range}
 \ran(w)=\{0,1,\ldots,n-1\},\qquad
 \forall a\in\{0,\ldots,n-1\}\ \forall N\ \exists i\ge N:\ w_i=a.
\end{equation}
Consequently $D_n=n-1$ for every $n\ge14$.
\end{theorem}

The lower bound holds for every integer alphabet. If $a_0<\cdots<a_{n-1}$ are distinct integers, then $a_{j+1}-a_j\ge1$, and hence $a_{n-1}-a_0\ge n-1$. Equality holds precisely when the set is an interval. Thus attaining the range in \eqref{eq:recurrent-range} proves optimality among \emph{all} integer alphabets of cardinality $n$.

Brown and Freedman \cite[conjecture following Theorem~9, pp.~595--596]{BF1987}
asked whether every bounded sequence of positive integers contains an
additive square. In terms of partial sums, this asks for a three-term
arithmetic progression whose indices also form an arithmetic progression.
Gabri\'c and Shallit \cite[Theorem~1]{GS2026} constructed an infinite
avoiding word on five integers. Liu and Liu \cite[Theorem~1.1]{LL4}
showed that four suffice. Once the number of letters is fixed, the
diameter becomes a separate extremal problem. We use the exact-range
convention of \cite[Section~1]{LL93}.

The fixed point in \cite[Section~2 and Appendix~A]{LL124} already uses
all fourteen letters of $\{0,\ldots,13\}$. The problem is to introduce
new letters without creating an equality of block sums at any scale.
Section~\ref{sec:phase} gives all $14\le n\le32$ by periodic shifts.
Sections~\ref{sec:markers} and~\ref{sec:lift} give every $n\ge27$ by
rounding prefix sums at synchronized cuts. Both constructions start from
the same substitution, which we reproduce in Appendix~\ref{app:source}.
Section~\ref{sec:scope} records the bounds for smaller alphabets. None
of those bounds is needed in the proof of Theorem~\ref{thm:main}.

\section{Two operations on prefix functions}\label{sec:operations}

The following observation gives a uniform margin at every scale. It uses the fact that a nonzero \emph{integer} second difference has absolute value at least one.

\begin{lemma}[Bounded-error preservation]\label{lem:bounded}
Let $P,Q,E:\N\to\Z$, let $d,\lambda$ be positive integers, let $c\in\Z$ and $B\in\N$, and suppose
\begin{equation}\label{eq:bounded}
 dQ(i)=\lambda P(i)+ci+E(i),\qquad 0\le E(i)\le B,
 \qquad \lambda>2B\ge0.
\end{equation}
For any $i,h\ge0$, the equality $\DD hQ(i)=0$ implies $\DD hP(i)=0$. In particular, if $\DD hP(i)\ne0$ for every $i\ge0$ and $h\ge1$, then the same is true of $Q$, and the integer word $Q(i+1)-Q(i)$ avoids additive squares.
\end{lemma}

\begin{proof}
Suppose $\DD hP(i)\ne0$. Taking second differences cancels the affine term and gives
\begin{equation}\label{eq:margin}
 d\DD hQ(i)=\lambda\DD hP(i)+\DD hE(i).
\end{equation}
The first summand on the right has absolute value at least $\lambda$, whereas $|\DD hE(i)|\le2B$. Their sum is nonzero. The actual prefix sum of the output word is $Q(i)-Q(0)$, which has the same second differences as $Q$.
\end{proof}

The error may depend on the full position. In particular, it can be chosen to prescribe individual output letters, provided its size and the integrality condition in \eqref{eq:bounded} are maintained. This freedom is the source of the expansion in Section~\ref{sec:lift}.

\begin{proposition}[Periodic phase modification]\label{prop:periodic}
Let $q,M\ge1$, and let $x$ be an additive-square-free integer word. Assume
\begin{equation}\label{eq:separation}
 q\nmid h\quad\Longrightarrow\quad
 \DD h{P_x}(i)\not\equiv0\pmod M
 \qquad(i\ge0,\ h\ge1).
\end{equation}
For arbitrary integers $k_0,\ldots,k_{q-1}$, the word
\begin{equation}\label{eq:phase-shift}
 y_i=x_i+M k_{i\bmod q}
\end{equation}
is additive-square-free.
\end{proposition}

\begin{proof}
Let $K(t)=\sum_{j<t} k_{j\bmod q}$. The output prefix sum is $P_x(t)+MK(t)$. If $q\nmid h$, its second difference is nonzero modulo $M$ by \eqref{eq:separation}. If $h=q\ell$, the two adjacent blocks of the periodic correction each contain $\ell$ complete periods, so $\DD hK(i)=0$. The remaining second difference is that of the source.
\end{proof}

The infinite hypothesis \eqref{eq:separation} has a finite certificate when $x_i\bmod M$ is periodic. If this periodic word is $g_0,\ldots,g_{q-1}$, let $G$ be the prefix sum of its infinite repetition and let $s=G(q)$. Then
\begin{equation}\label{eq:period-prefix}
 G(aq+r)=as+G(r),\qquad
 \DD {q\ell+d}G(aq+r)=\DD dG(r).
\end{equation}
The second equality uses the extended periodic prefix at $r+d$ and $r+2d$, including any crossed boundaries. It reduces all $q\nmid h$ to the $q(q-1)$ pairs $0\le r<q$, $1\le d<q$. The identity holds for arbitrary $a,\ell\ge0$.

\section{The source word}\label{sec:source}

Let $S$ be the substitution on $\{0,\ldots,13\}$ given in Appendix~\ref{app:source}. Each row has length 153, its sum is $702+45a$ for input $a$, and $S(13)$ begins with 13. Thus the nested words $S^j(13)$ define the fixed point
\begin{equation}\label{eq:source}
 x=S^\infty(13),\qquad x_{153i+r}=S(x_i)_r\quad(0\le r<153).
\end{equation}
Write $P=P_x$ and $F_r(a)=\sum_{0\le t<r}S(a)_t$. Summing complete images and a final partial image yields
\begin{equation}\label{eq:row-prefix}
 P(153i+r)=702i+45P(i)+F_r(x_i).
\end{equation}

We apply the descent criterion of \cite[Lemma~2.1]{LL124}. Put $u_r=F_r(13)$ and $v_r=F_r(0)$ for $0\le r<153$. Direct evaluation of the table gives two facts.
\begin{enumerate}
\item Every value $F_r(a)$ is either $u_r$ or $v_r+45a$. In 68 columns one of the two formulas holds for all $a$. Each of the other 85 columns satisfies $2(u_r-v_r)\not\equiv0\pmod{45}$.
\item Let $K_r=\{F_r(a)\bmod45:0\le a<14\}$, and extend the sets by $K_{153b+r}=702b+K_r$ in $\Z/45\Z$. For $0\le r<153$ and $1\le d<153$, every triple in
\begin{equation}\label{eq:triples}
 K_r\times K_{r+d}\times K_{r+2d}
\end{equation}
has nonzero second difference. The combined Cartesian products contain exactly 87,108 triples.
\end{enumerate}
Section~\ref{app:checks} gives the enumeration directly from the printed rows.

\begin{proposition}\label{prop:source}
The fixed point $x$ is additive-square-free. Every source letter occurs in each aligned block of length 153 and hence infinitely often.
\end{proposition}

\begin{proof}
Suppose a square has start $153i+r$ and half-length $h=153k+d$, with $0\le r,d<153$. At its three cuts, the row indices are
\begin{equation}\label{eq:row-cuts}
 i+jk+\left\lfloor\frac{r+jd}{153}\right\rfloor\qquad(j=0,1,2).
\end{equation}
In \eqref{eq:row-prefix}, the terms $702(i+jk)$ cancel in the second difference and the multiples of 45 vanish modulo 45. If $d\ne0$, the remaining residues form a triple in \eqref{eq:triples}, a contradiction. Thus $h=153k$ with $k>0$.

All cuts now have the same column $r$. In a pure column use the formula holding throughout. In a mixed column, a mixture of the constant and affine formulas at the three cuts would give, modulo 45, one of $\pm(u_r-v_r)$ or $\pm2(u_r-v_r)$. All are nonzero. The three cuts therefore use the same formula. The constant formula gives $45\DD kP(i)$. The affine formula gives $45\DD kP(i+1)$, since $P(i)+x_i=P(i+1)$. A source square consequently gives a source square of strictly smaller positive half-length. Choosing a square of least positive half-length is impossible.

Finally, each of the fourteen rows contains each of the fourteen letters, as checked in the table. Equation~\eqref{eq:source} identifies every aligned block with one of those rows.
\end{proof}

\section{Exact intervals of sizes 14 through 32}\label{sec:phase}

Every entry of every row satisfies $S(a)_r\equiv g_{r\bmod17}\pmod5$, where
\begin{equation}\label{eq:g}
 g=(3,2,4,3,4,0,4,1,0,3,1,3,2,1,0,2,0).
\end{equation}
Since $153=9\cdot17$, we have $x_i\equiv g_{i\bmod17}\pmod5$ at every position. The period sum is 33. For the periodic prefix $G$, the $17\cdot16=272$ residues $\DD dG(r)\bmod5$ have the distribution
\begin{equation}\label{eq:hist}
 (\#0,\#1,\#2,\#3,\#4)=(0,68,68,68,68).
\end{equation}
By \eqref{eq:period-prefix}, this excludes every half-length not divisible by 17, however large. Proposition~\ref{prop:periodic} therefore applies with $(q,M)=(17,5)$.

The exact values appearing at each phase are shown in Table~\ref{tab:phase}. These sets were computed from all fourteen rows, at all positions in each phase. For exactness in the infinite word, take any listed entry in a row $S(a)$. Each $S(b)$ contains the letter $a$, so each $S^2(b)$ contains the whole row $S(a)$. The containing row starts at a multiple of 153, which is also a multiple of 17. Hence every listed value occurs at its indicated phase in arbitrarily late aligned blocks. No value in the table is an unused letter of an ambient alphabet.

\begin{table}[htbp]
\centering
\caption{Exact source phase sets. All members occur infinitely often at their phases.}\label{tab:phase}
\begin{tabular}{cll}\toprule
Residue modulo 5 & Phases & Actual values\\\midrule
0 & $5,8,14,16$ & $\{0,5,10\}$\\
1 & $7,10,13$ & $\{1,6,11\}$\\
2 & $1$ & $\{2,12\}$\\
2 & $12$ & $\{2,7,12\}$\\
2 & $15$ & $\{7,12\}$\\
3 & $0,3,9,11$ & $\{3,8,13\}$\\
4 & $2,4,6$ & $\{4,9\}$\\\bottomrule
\end{tabular}
\end{table}

\begin{proposition}\label{prop:finite}
For every $14\le n\le32$ a period-17 modification $y_i=x_i+5k_{i\bmod17}$ has actual range $\{0,\ldots,n-1\}$, with every letter occurring infinitely often.
\end{proposition}

\begin{proof}
The number of target integers of residue $r$ is
\begin{equation}\label{eq:mr}
 m_r=1+\left\lfloor\frac{n-1-r}{5}\right\rfloor\quad(0\le r<5).
\end{equation}
For residues $r=0,1,3$, use the phase order of Table~\ref{tab:phase}, put $b=3$, and give the $j$th phase the shift
\begin{equation}\label{eq:shifts}
 k=\min(jb,m_r-b),\qquad j=0,1,\ldots.
\end{equation}
For residue 4 use $b=2$ and the same rule. Dividing the values of residue $r$ by 5 after subtracting $r$, a phase gives the interval
\begin{equation}\label{eq:interval-union}
 [\min(jb,m_r-b),\ \min(jb,m_r-b)+b-1]\cap\Z.
\end{equation}
If there are $c$ phases and $b\le m_r\le bc$, their left endpoints begin at zero, increase by at most $b$, and reach $m_r-b$. These intervals therefore have union $\{0,\ldots,m_r-1\}$. In the four groups $(r,b,c)=(0,3,4),(1,3,3),(3,3,4),(4,2,3)$ the required bounds hold throughout $14\le n\le32$.

For residue 2, set
\begin{equation}\label{eq:exception-shift}
 k_1=k_{15}=0,\qquad k_{12}=m_2-3.
\end{equation}
The first and third phase sets together give quotient values $\{0,1,2\}$. The middle set gives $\{m_2-3,m_2-2,m_2-1\}$. Since $3\le m_2\le6$, their union is $\{0,\ldots,m_2-1\}$. Combining the five residue classes gives exactly the target interval. Infinite occurrence follows from the exact phase sets, and avoidance follows from Proposition~\ref{prop:periodic}.
\end{proof}

Thus the nineteen equalities $D_n=n-1$ for $14\le n\le32$ follow from a single interval-coverage argument. The value 32 is the endpoint of the phase-coverage argument above. The next construction removes this parameter restriction.

\section{Synchronized cuts at unbounded scales}\label{sec:markers}

Call a source cut $j$ \emph{synchronized} when
\begin{equation}\label{eq:sync}
 28\mid j,\qquad 14\mid P(j).
\end{equation}
For every letter $a\in\{0,\ldots,13\}$, Table~\ref{tab:markers} gives two such cuts in $S^2(13)$, one immediately before $a$ and one immediately after $a$. Thus
\begin{equation}\label{eq:markers}
 x_{L_a}=a,\qquad x_{R_a-1}=a.
\end{equation}
The displayed prefix values can be evaluated directly on the word of length $153^2=23409$, or independently by two applications of \eqref{eq:row-prefix}. The table contains twenty-eight oriented marker entries at nineteen distinct cuts. Some cuts serve as both a left and a right marker for different letters.

% Begin marker-table.tex
\begin{table}[htbp]
\centering
\caption{Synchronized cuts in $S^2(13)$ with $x_{L_a}=a$ and $x_{R_a-1}=a$.}\label{tab:markers}
\begin{tabular}{rrrrr}\toprule
$a$ & $L_a$ & $P(L_a)$ & $R_a$ & $P(R_a)$\\\midrule
0 & 3584 & 27496 & 1148 & 9002\\
1 & 2268 & 17374 & 3584 & 27496\\
2 & 420 & 3430 & 15064 & 111118\\
3 & 1148 & 9002 & 3948 & 29498\\
4 & 448 & 3584 & 2268 & 17374\\
5 & 2184 & 16800 & 196 & 1694\\
6 & 20104 & 143360 & 2408 & 18578\\
7 & 16128 & 119182 & 3668 & 28000\\
8 & 2408 & 18578 & 420 & 3430\\
9 & 616 & 4970 & 2604 & 19978\\
10 & 5040 & 37114 & 644 & 5222\\
11 & 9884 & 73108 & 2184 & 16800\\
12 & 644 & 5222 & 6020 & 44632\\
13 & 196 & 1694 & 616 & 4970\\
\bottomrule
\end{tabular}
\end{table}
% End marker-table.tex

\begin{lemma}\label{lem:slots}
For $k\ge0$, put
\begin{equation}\label{eq:B}
 B_k=196\cdot153^{k+2}.
\end{equation}
Each $B_k$ is synchronized, and the source block beginning at $B_k$ of length $153^2$ is $S^2(13)$. The windows $[B_k,B_k+153^2)$ are pairwise disjoint. In each window, the cuts $B_k+L_a$ and $B_k+R_a$ are synchronized and satisfy the translated version of \eqref{eq:markers}.
\end{lemma}

\begin{proof}
The initial cut is $196=28\cdot7$, with
\begin{equation}\label{eq:seed}
 x_{196}=13,\qquad P(196)=1694=14\cdot121.
\end{equation}
If $j$ is synchronized and $x_j=13$, then $153j$ is synchronized and has letter 13. Indeed, $S(13)_0=13$ and
\begin{equation}\label{eq:scale}
 P(153j)=702j+45P(j).
\end{equation}
Both terms on the right are divisible by 14. Induction gives this assertion at $196\cdot153^t$ for every $t\ge0$. Since $x=S^2(x)$, the block at $153^2(196\cdot153^k)=B_k$ is $S^2(13)$. In particular
\begin{equation}\label{eq:translated-prefix}
 P(B_k+j)-P(B_k)=P(j)\qquad(0\le j\le153^2).
\end{equation}
The marker congruences and neighboring letters now translate. Finally $B_k+153^2<B_{k+1}=153B_k$, which separates all windows and every marker pair used below.
\end{proof}

\section{One construction for every \texorpdfstring{$n\ge27$}{n >= 27}}\label{sec:lift}

\begin{theorem}\label{thm:lift}
For every integer $n\ge27$, there is an explicit infinite additive-square-free word with actual range $\{0,\ldots,n-1\}$, and every target letter occurs infinitely often.
\end{theorem}

\begin{proof}
Define
\begin{equation}\label{eq:FQ}
 F(i)=2nP(i)+(n-1)i,\qquad 28Q(i)=F(i)+E(i),
\end{equation}
where the integers $E(i)$ will obey
\begin{equation}\label{eq:admissible}
 0\le E(i)\le n-1,\qquad E(i)\equiv-F(i)\pmod{28}.
\end{equation}
Such values exist at every cut. For $n\ge28$, take the least nonnegative residue modulo 28 as a default. For $n=27$, the number $F(i)=54P(i)+26i$ is even, so this residue is even and at most 26. This verifies the endpoint case without enlarging the error bound.

Every choice obeying \eqref{eq:admissible} gives integral $Q$. By Lemma~\ref{lem:bounded}, the word $y_i=Q(i+1)-Q(i)$ is additive-square-free, because
\begin{equation}\label{eq:strict}
 28\DD hQ(i)=2n\DD hP(i)+\DD hE(i),\qquad
 |\DD hE(i)|\le2(n-1)<2n.
\end{equation}
The same bounds give the following estimate for each letter.
\begin{align}\label{eq:letter-bound}
 0\le2nx_i
 &\le28y_i=2nx_i+n-1+E(i+1)-E(i)\notag\\
 &\le2nx_i+2(n-1)\le28n-2.
\end{align}
As $y_i$ is integral, it lies in $\{0,\ldots,n-1\}$.

It remains to attain every letter. At stage $k\ge0$, assign target $t=k\bmod n$ and put
\begin{equation}\label{eq:target}
 a=\left\lfloor\frac{14t}{n}\right\rfloor,\qquad
 u=14t-na,\qquad
 \delta=2u-(n-1)=28t-2na-(n-1).
\end{equation}
Then $0\le a\le13$, $0\le u<n$, and $1-n\le\delta\le n-1$.

If $\delta\ge0$, let $i=B_k+L_a$. The cut $i$ is synchronized and $x_i=a$. Set
\begin{equation}\label{eq:left-prescribe}
 E(i)=0,\qquad E(i+1)=\delta.
\end{equation}
Since $28\mid F(i)$ and $F(i+1)-F(i)=2na+n-1$, we have
\begin{equation}\label{eq:left-congruence}
 F(i+1)+\delta=F(i)+28t.
\end{equation}
Thus both values satisfy \eqref{eq:admissible}, and $y_i=t$.

If $\delta<0$, let $j=B_k+R_a$, the synchronized cut immediately after a source letter $a$. Set
\begin{equation}\label{eq:right-prescribe}
 E(j-1)=-\delta,\qquad E(j)=0.
\end{equation}
Now $28\mid F(j)$ and $F(j)-F(j-1)=2na+n-1$, so
\begin{equation}\label{eq:right-congruence}
 F(j-1)-\delta=F(j)-28t.
\end{equation}
Again the prescriptions are admissible and $y_{j-1}=t$.

All pairs are internal to the disjoint windows of Lemma~\ref{lem:slots}. They therefore impose no conflicting values of $E$. Use the default at every other cut. These prescriptions define a single infinite word. Target $t$ is prescribed at every stage $k=t+n\ell$, $\ell\ge0$, so it occurs beyond every cutoff. The range is consequently exactly the whole interval.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Use Proposition~\ref{prop:finite} for $14\le n\le32$ and Theorem~\ref{thm:lift} for $n\ge33$. Both constructions have the asserted exact range and infinite occurrence of every letter. The general lower bound following \eqref{eq:D} gives $D_n=n-1$.
\end{proof}

The proof also identifies why synchronized cuts are useful. The denominator 28 is twice the size of the source alphabet, and a synchronized cut makes $F(i)$ divisible by this denominator for \emph{every} parameter $n$. Depending on the sign of $\delta$, one uses a left or a right cut. The prescribed letter then consumes only the existing error allowance $n-1$. No new search is required when $n$ changes.

\subsection{Explicit witnesses and random access}

For the large-alphabet construction, define $a(t)$ and $\delta(t)$ by \eqref{eq:target}, and put
\begin{equation}\label{eq:witness}
 I_{t,\ell}=196\cdot153^{2+t+n\ell}+
 \begin{cases}
 L_{a(t)},&\delta(t)\ge0,\\
 R_{a(t)}-1,&\delta(t)<0.
 \end{cases}
 \qquad y_{I_{t,\ell}}=t.
\end{equation}
For each target letter the indices in \eqref{eq:witness} form an unbounded sequence of occurrences.

One can evaluate $x_i$ and $P(i)$ without constructing the prefix of length $i$. Read the base-153 digits of $i$ from left to right. Starting with $(a,j,p)=(13,0,0)$, a digit $r$ makes the simultaneous update
\begin{equation}\label{eq:random}
 (a,j,p)\longmapsto\bigl(S(a)_r,\ 153j+r,\ 702j+45p+F_r(a)\bigr).
\end{equation}
At the end, $a=x_i$ and $p=P(i)$. To evaluate $E(i)$, test whether $i$ is in a window \eqref{eq:B} and is one of its two prescribed cuts. Otherwise use the default residue. Equations~\eqref{eq:FQ} and \eqref{eq:random} thus determine any individual letter by integer arithmetic.

For example, take $n=33$ and $t=0$. Then $a=0$ and $\delta=-32$, so
we use the cut immediately after a zero. The first prescribed occurrence
of this target is at
\[
 I_{0,0}=196\cdot153^2+1148-1=4\,589\,311.
\]
The two errors are $32$ and $0$. Their difference cancels the tilt of
$32$ in \eqref{eq:FQ}, as required.

\begin{remark}\label{rem:recurrence}
Theorem~\ref{thm:main} asserts that each letter occurs infinitely often. It gives no bound on the gaps between successive occurrences and makes no claim of uniform recurrence of all factors.
\end{remark}

\clearpage
\section{Smaller alphabets and the least threshold}\label{sec:scope}

Each interval in Table~\ref{tab:spectrum} bounds the minimum $D_n$.
We do not assert that every intermediate diameter occurs.
Appendices~\ref{app:images}--\ref{app:five} prove the authors' previously
unpublished bounds. Each argument is independent of the other two.
The accompanying numerical files are part of the certificates.

\begin{table}[htbp]
\centering
\caption{Bounds on $D_n$ and alphabets attaining the upper bounds.
The last column locates the upper bound or the exact result.}\label{tab:spectrum}
\small
\setlength{\tabcolsep}{5pt}\renewcommand{\arraystretch}{1.04}
\begin{tabular}{@{}ccll@{}}
\toprule
$n$ & Bound on $D_n$ & Actual alphabet & Proof\\
\midrule
$1,2,3$ & $+\infty$ & None & \cite[\S1.1]{LL4}\\
$4$ & $[8,2815]$ & $\{1,1514,2799,2816\}$ & Appendix~\ref{app:four}\\
$5$ & $[5,124]$ & $\{0,6,101,116,124\}$ & \cite[Thm.~1.1(1)]{LL124}\\
$6$ & $[5,42]$ & $\{0,1,9,12,40,42\}$ & Appendix~\ref{app:images}\\
$7$ & $[6,20]$ & $\{0,1,2,4,16,18,20\}$ & Appendix~\ref{app:images}\\
$8$ & $[7,18]$ & $\{0,1,2,4,7,9,10,18\}$ & Appendix~\ref{app:images}\\
$9$ & $[8,18]$ & $\{0,1,2,4,7,9,10,11,18\}$ & Appendix~\ref{app:images}\\
$10$ & $[9,17]$ & $\{0,1,2,3,4,13,14,15,16,17\}$ & Appendix~\ref{app:images}\\
$11$ & $[10,16]$ & $\{0,1,2,4,6,7,8,10,12,14,16\}$ & Appendix~\ref{app:images}\\
$12$ & $[11,16]$ & $\{0,1,2,4,6,7,8,10,12,13,14,16\}$ & Appendix~\ref{app:images}\\
$13$ & $[12,15]$ & $\{0,1,2,3,4,6,7,9,11,12,13,14,15\}$ & Appendix~\ref{app:images}\\
$\ge14$ & $n-1$ & $\{0,\ldots,n-1\}$ & Theorem~\ref{thm:main}\\
\bottomrule
\end{tabular}
\end{table}

On at most three letters, every word of length eight contains two
adjacent nonempty blocks with identical multiplicities of each letter
\cite[Section~1.1, Table~1]{LL4}. Such blocks have equal sums under
every labeling. For four letters, subtract the least value and divide by
the gcd of the differences. Zhang \cite[Proposition~2 and the paragraph
on integer alphabets, p.~3]{Zhang2026} proves that primitive diameter
at most seven forces an additive square by length 168. Hence $D_4\ge8$. For four consecutive integers the maximum avoiding length is 50 \cite[Theorem~1 and Table~1]{FB2016}. The earlier
examples of diameters $9946$ on four letters \cite[Theorem~1]{LL9946}
and $93$ on six letters \cite[Theorem~1]{LL93} give weaker upper bounds.

\clearpage
The lower bound of $124$ in \cite[Theorem~1.1(2)]{LL124} applies to
injective relabelings of the first $8192$ terms of one specified sequence. For a global lower
bound, Appendix~\ref{app:five} shows that \emph{every} word of length $16\,774$
over $\{0,1,2,3,4\}$ contains an additive square. A five-element
alphabet of diameter four is a translate of this set, so $D_5\ge5$.
The other finite lower bounds follow by counting gaps.

Define
\begin{equation}\label{eq:threshold}
 N_* = \min\{N\ge1:\ \forall n\ge N,\ D_n=n-1\}.
\end{equation}
Theorem~\ref{thm:main} gives existence and the upper bound. Since
$D_5>4$, we obtain
\begin{equation}\label{eq:threshold-bounds}
 6\le N_*\le14.
\end{equation}
In fact $N_*=14$ if and only if $D_{13}>12$. Whether $D_{13}=12$
remains open. The argument uses no monotonicity of $D_n$.

\section*{Acknowledgements}
The authors used ChatGPT to assist with this research.

\clearpage
\appendix
\section{The full 153-uniform substitution}\label{app:source}

\noindent
The symbols \texttt{a}, \texttt{b}, \texttt{c} and \texttt{d} denote
$10,11,12$ and $13$. Read the three lines for each input consecutively
from left to right. Each line contains 51 symbols. The rows agree with
\cite[Appendix~A]{LL124}.

% Begin source-table.tex
\begingroup
\newcommand{\srow}[4]{%
\raisebox{-\baselineskip}{$S(\mathtt{#1})$} & \texttt{#2}\\
 & \texttt{#3}\\
 & \texttt{#4}\\}
\begin{center}
\fontsize{10}{11.5}\selectfont
\setlength{\tabcolsep}{10pt}
\begin{tabular}{@{}cl@{}}
\toprule
\normalfont Input & \normalfont Image in three consecutive lines\\
\midrule
\srow{0}
{324340410313210703243404103b37107032434041ad6371070}
{324340410313210703243404103b8210703243459b5dbdc6aca}
{8c9d9a9b5d682107032434041031dc6aca8c9d9541ad6371070}
\addlinespace[3.5pt]
\srow{1}
{dc9d95410313210703243404103b37107032434041ad6371070}
{324340410313210703243404103b8210703243459b5dbdc6aca}
{8c9d9a9b5d682107032434041031dc6aca8c9d9541ad6371070}
\addlinespace[3.5pt]
\srow{2}
{dc9d9a9ba3b8210703243404103b37107032434041ad6371070}
{324340410313210703243404103b8210703243459b5dbdc6aca}
{8c9d9a9b5d682107032434041031dc6aca8c9d9541ad6371070}
\addlinespace[3.5pt]
\srow{3}
{dc9d9a9ba3bdcbac53243404103b37107032434041ad6371070}
{324340410313210703243404103b8210703243459b5dbdc6aca}
{8c9d9a9b5d682107032434041031dc6aca8c9d9541ad6371070}
\addlinespace[3.5pt]
\srow{4}
{dc9d9a9ba3bdcbaca8c9d954103b37107032434041ad6371070}
{324340410313210703243404103b8210703243459b5dbdc6aca}
{8c9d9a9b5d682107032434041031dc6aca8c9d9541ad6371070}
\addlinespace[3.5pt]
\srow{5}
{dc9d9a9ba3bdcbaca8c9d9a96031dc6ac532434041ad6371070}
{324340410313210703243404103b8210703243459b5dbdc6aca}
{8c9d9a9b5d682107032434041031dc6aca8c9d9541ad6371070}
\addlinespace[3.5pt]
\srow{6}
{dc9d9a9ba3bdcbaca8c9d9a96031dc6aca8c9d9541ad6371070}
{324340410313210703243404103b8210703243459b5dbdc6aca}
{8c9d9a9b5d682107032434041031dc6aca8c9d9541ad6371070}
\addlinespace[3.5pt]
\srow{7}
{dc9d9a9ba3bdcbaca8c9d9a96031dc6aca8c9d9a9b5dbdc6570}
{324340410313210703243404103b8210703243459b5dbdc6aca}
{8c9d9a9b5d682107032434041031dc6aca8c9d9541ad6371070}
\addlinespace[3.5pt]
\srow{8}
{dc9d9a9ba3bdcbaca8c9d9a96031dc6aca8c9d9a9b5dbdc6aca}
{8c9840410313210703243404103b8210703243459b5dbdc6aca}
{8c9d9a9b5d682107032434041031dc6aca8c9d9541ad6371070}
\addlinespace[3.5pt]
\srow{9}
{dc9d9a9ba3bdcbaca8c9d9a96031dc6aca8c9d9a9b5dbdc6aca}
{8c9d9a9b5813210703243404103b8210703243459b5dbdc6aca}
{8c9d9a9b5d682107032434041031dc6aca8c9d9541ad6371070}
\addlinespace[3.5pt]
\srow{a}
{dc9d9a9ba3bdcbaca8c9d9a96031dc6aca8c9d9a9b5dbdc6aca}
{8c9d9a9b5d6876ac53243404103b8210703243459b5dbdc6aca}
{8c9d9a9b5d682107032434041031dc6aca8c9d9541ad6371070}
\addlinespace[3.5pt]
\srow{b}
{dc9d9a9ba3bdcbaca8c9d9a96031dc6aca8c9d9a9b5dbdc6aca}
{8c9d9a9b5d6876aca8c9d954103b8210703243459b5dbdc6aca}
{8c9d9a9b5d682107032434041031dc6aca8c9d9541ad6371070}
\addlinespace[3.5pt]
\srow{c}
{dc9d9a9ba3bdcbaca8c9d9a96031dc6aca8c9d9a9b5dbdc6aca}
{8c9d9a9b5d6876aca8c9d9a9b5dbd710703243459b5dbdc6aca}
{8c9d9a9b5d682107032434041031dc6aca8c9d9541ad6371070}
\addlinespace[3.5pt]
\srow{d}
{dc9d9a9ba3bdcbaca8c9d9a96031dc6aca8c9d9a9b5dbdc6aca}
{8c9d9a9b5d6876aca8c9d9a9b5dbdc6acad243459b5dbdc6aca}
{8c9d9a9b5d682107032434041031dc6aca8c9d9541ad6371070}
\bottomrule
\end{tabular}
\end{center}
\endgroup
% End source-table.tex
\clearpage

\subsection{Finite checks}\label{app:checks}

For each row $a$, form all 154 prefix sums $F_0(a),\ldots,F_{153}(a)$. Verify the row length and sum, the two-form condition, and the pure or mixed classification. For every $r\in\{0,\ldots,152\}$ and $d\in\{1,\ldots,152\}$, form the three sets
\begin{equation}\label{eq:enumeration}
 \left\{702\left\lfloor\frac{r+jd}{153}\right\rfloor+
 F_{(r+jd)\bmod153}(a)\pmod{45}:0\le a<14\right\},\quad j=0,1,2.
\end{equation}
Discard duplicates within each set, then enumerate the Cartesian product. This gives 87,108 tests. It includes all possible combinations of source letters at the three cuts, so it does not rely on guessing which triples actually occur.

For example, if $r=152$ and $d=77$, the three columns are $152,76,0$
and their carry terms are $0,702,1404$. Ignoring these terms would
test different residues.

The modulo-5 certificate uses the same convention for crossed boundaries, with period 17 and period sum 33. Its 272 tests give \eqref{eq:hist}. The exact phase sets come from all positions $r+17b<153$ in all rows. Counting each value separately at each phase gives 46 phase--value pairs. The nineteen target intervals contain a total of $\sum_{n=14}^{32}n=437$ target-letter witnesses. The witnesses certify coverage. The descent and periodic identities prove avoidance for all half-lengths.

For the new construction, directly concatenate the 153 rows selected by $S(13)$, sum its 23,409 letters, and verify Table~\ref{tab:markers}. Independently evaluate the same values by \eqref{eq:random}. The proof uses only the twenty-eight markers, the seed \eqref{eq:seed}, and the recurrence \eqref{eq:scale} to obtain infinitely many synchronized copies.

\section{Uniform images on six through thirteen letters}\label{app:images}
For the fixed point $x=S^\infty(13)$ in Appendix~\ref{app:source}, put $w^{(n)}=R_n(x)$.
As in \eqref{eq:prefix}, all indices start at zero and
$\dd hP(i)=P(i)-2P(i+h)+P(i+2h)$.
Each file \name{R6.txt} through \name{R13.txt} lists the fourteen images
of $0,\ldots,13$ in order, one per line.

\subsection*{A common test}
Write $R=R_n$, let $q$ be its row length and $F_r(a)$ the sum
of the first $r$ entries of $R(a)$. Verify $F_q(a)=C+ma$ and put
$u_r=F_r(13)$, $v_r=F_r(0)$ for $r<q$. We use the following two tests
from \cite[Lemma~2.1]{LL124}.
\begin{enumerate}
\item Check $F_r(a)\in\{u_r,v_r+ma\}$ for all $a$. If neither formula
holds throughout the column, check $2(u_r-v_r)\not\equiv0\pmod m$.
\item Form $K_{bq+r}=bC+\{F_r(a):0\le a<14\}$ in $\Z/m\Z$.
For $0\le r<q$ and $1\le d<q$ check $z_0-2z_1+z_2\ne0$
for every $(z_0,z_1,z_2)\in K_r\times K_{r+d}\times K_{r+2d}$.
\end{enumerate}
Indeed, with $P=P_x$ the output prefix at $qi+r$ equals
$Ci+mP(i)+F_r(x_i)$. Suppose a square has half-length $qk+d$, $0\le d<q$.
The terms $C(i+jk)$ cancel and the sets $K$ account for all carries.
Thus $d=0$ by the second test. Mixing formulas would contribute
$\pm(u_r-v_r)$ or $\pm2(u_r-v_r)$ modulo $m$ in a mixed column.
Hence all three cuts use a common formula.
The resulting second difference is $m\dd kP(i)$ or $m\dd kP(i+1)$, both
nonzero for $k>0$ by Proposition~\ref{prop:source}.

\clearpage
\begingroup
\small
\setlength{\textfloatsep}{8pt}
\setlength{\intextsep}{7pt}
\setlength{\abovedisplayskip}{5pt}
\setlength{\belowdisplayskip}{5pt}
\setlength{\abovedisplayshortskip}{3pt}
\setlength{\belowdisplayshortskip}{3pt}
\begin{table}[ht]
\caption{All tests pass. The final column is the minimum number of
occurrences of any required letter in any one row.}\label{tab:images}
\centering\small
\begin{tabular}{@{}rrrrrrrr@{}}\toprule
$n$ & $q$ & $C$ & $m$ & Pure & Mixed & Triples & Minimum\\
\midrule
6  &405&4248&252&73&332&984\,000&26\\
7  &270&1449&108&46&224&443\,960&12\\
8  &297&1242&81&132&165&329\,604&6\\
9  &297&1323&81&132&165&329\,604&6\\
10 &255&1260&90&45&210&391\,912&3\\
11 &162&729&54&72&90&97\,704&4\\
12 &162&783&54&72&90&97\,704&2\\
13 &153&729&45&68&85&87\,108&3\\
\bottomrule\end{tabular}
\end{table}
Each row contains exactly the alphabet in Table~\ref{tab:spectrum}.
Thus every required letter occurs infinitely often.

\subsection*{Recovering the rows}
In each construction fix $a\in\{0,\ldots,13\}$ and put $s=S(a)$.
The rows can be used directly in the two tests summarized in
Table~\ref{tab:images}. The descriptions below give a second way to obtain the entries.

\smallskip\noindent
\textit{Six letters.}
Use the two banks, index pairs and cut pairs of
\cite[Appendix~A]{LL124}, reproduced in \name{six.json}.
For $0\le b<15$ and $0\le y<14$ let $f_{14b+y}$ be the value in
\cite[Eq.~(3.3)]{LL124}. Explicitly, select the high bank if
$(b,y)\le\mathrm{cut}[a]$ lexicographically and the low bank otherwise.
For its $y$th pair $(k,z)$ and entry $M_{kb}$, put
\[
 f_{14b+y}=6b+z+M_{kb}+18a\,\mathbf 1_{\rm low},\qquad f_{210}=162+18a.
\]
No selected entry is blank and $f_0=0$. In each of fifteen copies of $B$
add $14(f_{14b+y+1}-f_{14b+y})$ at position $J_y$ of copy $b$, where
\[
\begin{aligned}
 B&=(12,9,1,9,0,9,12,0,1,0,12,0,9,0,12,1,0,1,9,0,1,0,12,9,0,12,1),\\
 J&=(0,4,6,7,9,10,11,13,14,16,19,21,24,25).
\end{aligned}
\]
The only nonzero changes take $0$ to $42$ and $12$ to $40$.

\smallskip\noindent
\textit{Seven through eleven letters.}
Read each string in Table~\ref{tab:masks} digit by digit. Repeat $B$
and its mask $M$ together. At each nonzero position of $M$ consume
one digit $u$ and add $m' u$ to the corresponding digit of $B$.
The mask entry itself is never a multiplier. For $n=7,10$ take the
210 digits on line $a$ of \name{digits.txt}, in order. For $n=8,11$
take $u_j=\lfloor s_j/5\rfloor-\mathbf1_{j\bmod17=15}$. Stop at the
end of the data, after 15 or 9 periods, respectively. For $n=9$ use
the row for $n=8$ and add 9 at all positions $3\pmod{33}$.
\begin{table}[ht]
\centering
\caption{Base words and masks. Leading zeros are significant.}\label{tab:masks}
\footnotesize\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}rrll@{}}\toprule
$n$&$m'$&$B$&$M$\\\midrule
7&6&\name{010240212402414024}&\name{303320303233202332}\\
8&9&\name{010210407010402407010407027010407}&\name{101011010111010010101010100111000}\\
10&5&\name{01214204014313032}&\name{03332332332230320}\\
11&6&\name{240212402414024010}&\name{111111111101111111}\\
\bottomrule\end{tabular}
\end{table}

\noindent\textit{Twelve letters.}
Use $t=(1,2,0,4,2,0,1,0,4,2,0,4,1,4,2,0,4,2)$. For $0\le b<9$,
the $b$th block is $t$ with $6\lfloor s_{17b+j}/5\rfloor$ added at
each position $0\le j<17$. Its last letter stays equal to 2.

\clearpage
\noindent\textit{Thirteen letters.}
Put $v_j=f(j\bmod17,s_j)$ for $j<153$, with $v_{153}=0$.
The only nonzero values of $f$, listed as $(t,z,f(t,z))$, are
$(3,8,1),(4,4,2),(7,1,1),(7,6,2),(10,1,2),(10,11,1),(16,5,1)$.
For $t=j\bmod17$ set
\[
\begin{aligned}
 g&=(2,3,4,3,0,4,2,0,2,1,0,4,1,4,2,1,3),\\
 k&=(0,0,0,-2,2,0,-1,1,0,-1,2,0,0,0,0,-1,0),\\
 R_{13}(a)_j&=g_t+5\bigl(\lfloor s_j/5\rfloor+k_t+v_{j+1}-v_j\bigr).
\end{aligned}
\]
In particular, $R_{13}$ is applied to the fixed point of $S$.

\section{Four integers of diameter 2815}\label{app:four}
The complete input is \name{D2815.json}. Its sixteen records, indexed by
\[
 A=\{0,1,2,5,8,11,14,15,16,17,20,23,26,29,30,31\},
\]
give images $\phi(a)$ of length 68 and rows $R_a$ of length $N=27\,540$
in the fields \name{phi} and \name{row}. Read the digits $0,1,2,3$ as
$2799,1514,1,2816$, respectively. Write $\pi(a)=\min(a,30)$, keeping
30 and 31 distinct in all lookups. Since $\phi(30)$ starts with 30,
$s=\phi^\infty(30)$ exists. The desired word is $R_{s_0}R_{s_1}\cdots$.
Its first row has digit counts $(6942,6798,6323,7477)$.

Let $V$ be the prefix sum of $\pi(s)$ and $P$ that of the output.
Write $H_a,F_a$ for the corresponding prefix sums within the two
images of $a$. With $\beta=46\,653\,115$, $\mu=137\,709$, the rows give
$0\le H_a\le1500$, $H_a(68)=150+45\pi(a)$ and
$F_a(N)=\beta+\mu\pi(a)$. Thus
\[
 V(68n+r)=150n+45V(n)+H_{s_n}(r),\quad
 P(Nn+i)=\beta n+\mu V(n)+F_{s_n}(i).
\]
Always use the offset zero of the next row at a boundary.

\subsection*{Necessary conditions}
For three ordered source indices $n,n+h,n+h+q$ let $x,y,z$ be their
letters, $d=q-h$, $c=\min(2,h,q)$ and $w=V(n)-2V(n+h)+V(n+h+q)$.
Both gaps may vanish. An output square with offsets $i,j,k\in[0,N)$
would satisfy
\begin{equation}\label{eq:match}
 Nd=2j-i-k,\qquad \mu w=2F_y(j)-F_x(i)-F_z(k)-\beta d .
\end{equation}
Hence $|d|\le1$. The extrema of $E_a(i)=NF_a(i)-\beta i$ including
row ends are $-1\,592\,296\,895$ and $114\,484\,521\,895$. Eliminating $d$
gives $|w|\le\lfloor2(\max E-\min E)/(N\mu)\rfloor=61$.

\subsection*{Closure of the source states}
Start with $(d,c,x,y,z,w)=(0,0,30,30,30,0)$. For each
$r,t,u\in\{0,\ldots,67\}$ take the letters at those offsets in
$\phi(x),\phi(y),\phi(z)$ and update
\[
\begin{aligned}
 &h'=68h+t-r,\qquad q'=68q+u-t,\qquad d'=q'-h',\\
 &w'=45w+150d+H_x(r)-2H_y(t)+H_z(u),\qquad c'=\min(2,h',q').
\end{aligned}
\]
Retain nonnegative gaps, $|d'|\le1$ and $|w'|\le72$. Use
$h=c+\max(-d,0)$, $q=c+\max(d,0)$. These are exact for $c<2$.
For $c=2$ they are lower bounds, and both child gaps are at least 69.
Iterate until closed. Conversely, dividing the three indices by 68
and taking floors preserves order. A child in the band has
$68|d|\le1+134$ and then $45|w|\le72+150+3000<45\cdot73$.
Thus all ancestors remain in the band and eventually reach the seed.
The closure has $93\,981$ states.

\subsection*{Terminal test}
Group the $440\,640$ cuts by $(i,F_x(i)\bmod\mu)$, retaining each letter
and sum. For each ordered pair of endpoints of like parity try
$j=(i+k)/2$ and its translate by $N/2$ modulo $N$. These are all
solutions of the length congruence. Recover $d$ from \eqref{eq:match},
then enumerate all middle records making $w$ integral. For each
$c=0,1,2$ test membership when $Nh+j-i$ and $Nq+k-j$ are positive.
The $70\,552$ groups give $52\,116\,266$ integral triples and
$105\,430\,417$ positive-gap tests. None belongs to the closure.
This excludes every square and proves $D_4\le2815$.

\clearpage
\endgroup
\section{Excluding five consecutive integers}\label{app:five}
\noindent\textbf{Claim.}
Every word of length $16\,774$ over $I=\{0,1,2,3,4\}$ contains an
additive square of half-length at most 71.

Let $A_H$ mean avoidance through half-length $H$. For a vector $B$ let
$G_B$ bound the lengths of runs omitting $a$ by $B_a$, including runs
at either end. We abbreviate a symmetric vector by its first three
entries. Under $A_{31}$ we have $G_{(50,62,55)}$. Indeed the maximal
avoiding lengths on $\{0,1,2,3\}$, $\{0,1,2,4\}$, $\{0,1,3,4\}$ are
$50,62,55$, respectively
\cite[Theorem~1 and Table~1]{FB2016}, \cite[Proposition~2]{Zhang2026}.
The first excluded lengths are at most 63, so half-lengths through
31 suffice. Translation and reflection give the other cases.

\subsection*{One step of the finite exclusion}
Assume $A_{71}$ and the current gap bounds. If $B_a=g$, a length-$g$
run $U$ omitting $a$ in the interior must be flanked by $a$ on both
sides. Generate all possible anchors $aUa$ by appending every allowed
letter and testing all newly completed squares and gap constraints.
Reversal permits keeping $U\le U^{\rm rev}$ in lexicographic order.
Reflection $z\mapsto4-z$ pairs the cases for $a$ and $4-a$.
Every anchor contains all five letters, since $g\ge10$ and no
eight-letter factor can use only three letters.

At a word with cuts $[l,r]$ select one end $i$, with outward sign
$s=-1$ on the left and $s=1$ on the right. An extension by $z$ gives
$P(i+s)=P(i)+sz$. For every $h\le71$ with $2h-1\le r-l$, reject
\[
 z=s\bigl(2P(i-s(h-1))-P(i-s(2h-1))-P(i)\bigr).
\]
These are exactly the choices creating a new square. If the first
$B_j$ letters inward omit $j$, the extension must be $j$. Either end
may be chosen, since an ambient word extends both ends. Branch over
all choices that remain, preferring the end with fewer choices.

A closed subtree returns an interval of old letters sufficient for
a contradiction at their fixed coordinates. At a leaf each rejection
uses $2h-1$ or $B_j$ adjacent letters. Take the smallest interval
containing the witnesses used. At a branching node, if one child's
interval omits its new letter, the contradiction already holds for the
parent, independently of that letter. Otherwise join the immediate
witnesses and all child intervals with their new letters removed.
Induction proves that every ambient solution agreeing with the
returned interval is impossible. Only completed trees are used.

If the largest distance visited beyond either end of the anchor is
$\rho$, remove $\rho+2$ letters at each end of the ambient word.
Any surviving run of length $g$ would have its flanking letters,
the visited context, and one further letter on each side for the final
tests. Its anchor has been excluded. Thus $B_a$ decreases by one in
the remaining factor. Earlier bounds persist under restriction.

\subsection*{Combining the first two families}
In the first family constrain only the extreme letters $0,4$.
Let $E_g$ denote the margin per end needed to bound both gaps by $g$.
Start with $E_g=0$ for $g\ge50$. For $g=50,\ldots,26$ the corresponding
row gives $E_{g-1}=E_g+\rho_g+2$, ending at $E_{25}=888$.

For the second family let $L_g$ be the margin giving the uniform
bound $g$, starting at $L_{62}=0$. For $g=62,\ldots,30$ use the
rows for $a=1$ and, when $g\le55$, also $a=2$. For larger $g$ the
initial bound for 2 suffices. These rows assume only the uniform
bound $g$. With $v_g$ their largest radius, intersect the resulting
interior with the one obtained independently for $0,4$. This gives
\[
 L_{g-1}=\max\{L_g+v_g+2,E_{g-1}\},\qquad L_{29}=1093 .
\]
Thus $(25,29,29)$ holds after removing $\max(E_{25},L_{29})=1093$
letters at each end. The remaining four families in Table~\ref{tab:gap}
lower one component per row in the supplied order.
\clearpage
\begin{table}[ht]
\centering
\caption{The 140 required extension rows. Margins are cumulative
per end. The first two families overlap.}\label{tab:gap}
\small\begin{tabular}{@{}lrrr@{}}\toprule
Data table & Rows & Resulting bounds & Margin\\
\midrule
\name{extreme} &25&$(25,62,55)$&888\\
\name{joint} &59&$(25,29,29)$&1093\\
\name{profile} &14&$(23,25,21)$&2207\\
\name{jump} &2&$(23,23,21)$&2399\\
\name{extra} &7&$(21,22,17)$&3062\\
\name{descent} &33&$(9,9,9)$&6444\\
\bottomrule\end{tabular}
\end{table}

The tables count $144\,921\,439\,894$ two-sided node visits.
All visited words have length at most 142 except in the first family's
$g=26$ row. There the maximum is 143, and a separate run restricted
to $h\le71$ gives the same 224 anchors and $290\,269\,194$ visits.
For the other rows even a trial extension has length at most 143.

\subsection*{The final graph}
Every length-ten factor now contains all five letters. At level $h=5$
take all avoiding length-nine words as vertices, and the avoiding
length-ten words satisfying this coverage condition as edges from
prefix to suffix. Repeatedly remove all vertices without an incoming
or an outgoing edge in simultaneous rounds. After stabilization, use
two-edge paths for the next vertices and three-edge paths for the next
edges, retaining their full word identities. Discard an edge if the
whole new window is a square of half-length $h+1$. All shorter tests
are inherited from overlapping windows.

A path loses at most one edge at each end per round. Lifting then
reduces its edge count by two. The recorded depths for levels 5 through
36 sum to 1906. At level 36 there remain 74 vertices and 74 edges.
At level 37 there are no edges even before deletion. Thus we need
no allowance for the last round that deletes isolated vertices.
A length-$3886$
word satisfying coverage and $A_{37}$ would still give
$3886-9-2\cdot1906-2(37-5)=1$ edge there, a contradiction.
Finally $16\,774=2\cdot6444+3886$. This proves the claim, hence
$D_5\ge5$ by translation.

\end{document}